\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Recovery depth and intrinsic dimension}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Recovery Depth and Intrinsic Dimension of Point Spectra},
  pdfkeywords={Rational points, field extensions, essential dimension, recovery depth, quadratic forms}}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{nequal}{2260}
  \pdfglyphtounicode{nelement}{2209}
  \pdfglyphtounicode{dashedarrowright}{21E2}
  \pdfglyphtounicode{notlessequal}{2270}
  \pdfglyphtounicode{subsetnoteql}{228A}
  \pdfglyphtounicode{tfm:txsyb/A}{1D538}
  \pdfglyphtounicode{tfm:txsyb/P}{2119}
  \pdfglyphtounicode{tfm:txsyb/Q}{211A}
  \pdfglyphtounicode{tfm:txmia/M}{1D510}
  \pdfglyphtounicode{tfm:txsy/L}{2112}
\fi
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\Q}{\mathbb Q}
\newcommand{\PP}{\mathbb P}
\newcommand{\T}{\Omega_k}
\newcommand{\LL}{\mathcal L_k}
\newcommand{\Spec}{\operatorname{Spec}}

\newcommand{\Br}{\operatorname{Br}}
\newcommand{\Gal}{\operatorname{Gal}}

\newcommand{\Z}{\mathbb Z}
\newcommand{\FF}{\mathbb F}
\newcommand{\trd}{\operatorname{trdeg}}

\newcommand{\MM}{\mathcal M}
\newcommand{\ee}{\varnothing}
\newcommand{\ol}{\overline}
\newcommand{\pf}[1]{\langle\!\langle #1\rangle\!\rangle}
\newcommand{\hd}[1]{\par\smallskip\noindent\textit{#1.}\enspace\ignorespaces}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\begin{document}
\title{Recovery Depth and Intrinsic Dimension\\of Point Spectra}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle

\begin{abstract}
The point spectrum of a finite-type \(k\)-scheme records which extensions of \(k\) carry a point. Suppose \(Q\) implies a given point spectrum \(P\) over every extension. What is the least transcendence degree up to which agreement forces equality? We give a closure criterion for this recovery depth \(\gamma(P)\) and bound it by the least presentation dimension \(d(P)\). Over number fields, equality holds in dimensions zero and one and under a higher-dimensional criterion involving towers of fibrations. After a finite extension of constants, we construct a quadratic form on a function field that stays anisotropic under the scalar extensions of all self-embeddings fixing the original constants. A finite set of targets handles translated isogenies of even degree. Over \(\Q\) we construct smooth projective geometrically integral varieties of every positive recovery depth with identical answers on all algebraic extensions and on all algebraic extensions of each completion. For every \(m\ge1\), imposing one of two fixed conic conditions on the same example of depth \(2m\) gives depths \(1\) and \(2m+1\), respectively.
\end{abstract}

\noindent\textbf{Keywords:} Rational points, essential dimension, transcendence degree, Pfister forms, abelian varieties.

\noindent\textbf{2020 Mathematics Subject Classification:} 14G05, 14G25, 11E81, 14K15, 12L12.

\section{How many transcendental parameters must be tested?}

Let \(X\) be a finite-type scheme over a field \(k\). Its \emph{point spectrum} is the predicate
\[
 P_X(K)=1\quad\Longleftrightarrow\quad X(K)\ne\ee
 \qquad(K/k\text{ any field extension}).
\]
We call \(X\) a presentation of \(P_X\) and identify presentations with equal spectra. Write \(0\) and \(1\) for the constant spectra of the empty scheme and \(\Spec k\), respectively. Write \(Q\le P\) if \(Q(K)=1\) implies \(P(K)=1\) for every \(K/k\). A product gives \(P\wedge Q\) and a disjoint union gives \(P\vee Q\). All competitors in this paper are point spectra of finite-type schemes, with no bound on their dimension.

Suppose that \(Q\le P\) is known. One can try to prove the converse by testing algebraic extensions, then function fields of curves, and successively fields of higher transcendence degree. For a nonzero \(P\) define the \emph{recovery depth} and the \emph{intrinsic dimension} by
\begin{align}
 \gamma(P)&=\min\{t\in\Z_{\ge0}:\ \forall Q\le P,\ 
    (Q|_{\le t}=P|_{\le t}\ \Longrightarrow\ Q=P)\},\label{defgam}\\
 d(P)&=\min\{\dim X:P_X=P\}.\label{defd}
\end{align}
Here the restriction uses all \(K/k\) with \(\trd_k K\le t\). The hypothesis \(Q\le P\) is imposed on \emph{all} fields before any tests are made. The test asks only for the reverse implication. Even if \(P\) admits a proper presentation, we allow nonproper competitors.

For distinct spectra let \(\delta(P,Q)\) be the least transcendence degree of a field on which their answers differ. For \(Q<P\) a distinguishing point on a presentation of \(P\) descends to the residue field of its image. The answer for \(Q\) stays negative there since points ascend under extension. Thus
\begin{equation}\label{worst}
 \gamma(P)=\max_{Q<P}\delta(P,Q)\le d(P).
\end{equation}
The maximum exists because \(0<P\) and the preceding descent bounds every term. A test bound \(t\) works precisely when it is at least this maximum. To prove equality for \(d(P)>0\) we must construct a single strict competitor that passes \emph{all} tests of transcendence degree below \(d(P)\).

\begin{theorem}[Recovery and dimension]\label{overview}
For any field \(k\) and any point spectrum \(P\ne0\), let \(\MM(P)\) denote the minimal positive types, \(\lambda\) their least transcendence degrees and \(A_t(P)\) the positive types of finitely generated fields of transcendence degree at most \(t\), as defined in Section~\ref{types}. Then
\[
 \gamma(P)=\min\{t\in\Z_{\ge0}:\MM(P)\subseteq\ol{A_t(P)}\}
 \ \le\ \max_{m\in\MM(P)}\lambda(m)=d(P).
\]
Now suppose \(k\) is a number field. The depth is unchanged if \(Q\) must also agree with \(P\) on all large field extensions, equivalently on all \(K((z))\) for \(K/k\). Moreover \(\gamma(P)=d(P)\) in each of the following cases.
\begin{enumerate}
\item \(d(P)\le1\).
\item Some minimal positive type of rank \(d=d(P)>0\) is represented in transcendence degree \(d\) by a field whose smooth projective model over its constant field has Kodaira dimension at least \(d-1\) or maximal Albanese dimension.
\item Some minimal positive type of rank \(d(P)>0\) has a representative of that transcendence degree satisfying the tower hypotheses of Theorem~\ref{towerthm}.
\end{enumerate}
\end{theorem}

A type records the truth values of all point spectra. For \(d(P)>0\), equality asks whether one minimal positive type of highest rank can be distinguished by finitely many truth values from every positive test of smaller transcendence degree.

\begin{theorem}[One fixed collection of arithmetic answers]\label{fixed}
There is a smooth conic \(C/\Q\) and, for every \(n\ge1\), a smooth projective geometrically integral variety \(Y_n/\Q\) with spectrum \(P_n\) such that
\[
 \gamma(P_n)=d(P_n)=n,\qquad
 P_n(K)=P_C(K)
\]
whenever \(K/\Q\) is algebraic or \(K/\Q_v\) is algebraic for any place \(v\). For every \(m\ge1\) one has
\[
 P_{2m}\wedge P_C=P_C,\qquad
 P_{2m+1}=P_{2m}\wedge P_B
\]
for one further fixed conic \(B/\Q\). In particular the same starting spectrum of depth \(2m\) admits two conic conditions giving depths \(1\) and \(2m+1\), respectively.
\end{theorem}

In this family \(\delta(P_n,P_C)=1\) for every \(n\ge2\), even though \(\gamma(P_n)=n\). Section~\ref{distinguish} exhibits the distinguishing fields. Thus the depth in \eqref{worst} cannot in general be read from a comparison with a fixed reference spectrum. The examples all satisfy \(\gamma=d\). We leave the general equality over number fields open.

\subsection*{Context and strategy}
Point spectra are equivalently existential sentences in the language of rings with constants from \(k\), modulo equivalence over extensions of \(k\). Use finite affine covers in one direction, and disjunctions of systems of polynomial equations with inverse variables for inequations in the other. For related operations on point spectra see \cite{Li}. Daans, Dittmann and Fehm \cite[Definition~6.7 and Corollary~6.23]{DDF} characterize essential dimension of existentially defined functors by the least dimension of a presentation. In the case of a sentence their functor takes values in the subsets of a singleton. Thus \(d(P_X)\) in \eqref{defd} is the canonical dimension of \(X\) in their sense. One may pass from a finite-type scheme to the disjoint union of reduced affine strata without changing the predicate or increasing dimension. Essential dimension asks for small fields of definition for individual positive answers. Formula~\eqref{defgam} tests equality against all smaller spectra. The question is when this test recovers the dimension itself.

For smooth proper varieties, generic points and the Lang--Nishimura lemma connect these questions to rational self-maps \cite{Merkurjev,Poonen}. Krashen and Lieblich \cite{KL} compare division algebras by common splitting fields under bounds on transcendence degree. Our competitors range over all finite-type spectra. Mazur and Rubin \cite[Definition~1.7 and Theorem~1.10]{MR} compare the finite extensions generated by single points and prove a rigidity result for curves when one has genus zero. We show in Section~\ref{distinguish} that even these sets of extensions coincide for our higher-dimensional examples.

The use of Pfister forms to detect transcendence degree and the valuation argument for anisotropy go back to work of Pop \cite[Fact~1.3]{PopDim} and Poonen \cite[Proposition~A.3 and Lemmas~A.4--A.5]{Uniform}. Here we need \emph{one choice of parameters for all self-embeddings} of the same function field. Sections~\ref{types} and~\ref{separation} turn this uniform condition into a strict competitor. Sections~\ref{local} and~\ref{tower} establish it for towers by finding, for each map, a point defined over an odd-degree local extension above one of finitely many targets.

The example in Section~\ref{familysec} can be read independently of the tower argument. It uses only Corollary~\ref{odd} from Section~\ref{separation}. Theorem~\ref{family} gives the inclusion order among the resulting spectra, and Example~\ref{explicit} gives an equation for \(Y_2\).

\section{Minimal types and the exact test}\label{types}

Let \(\LL\) be the set of point spectra over \(k\). For each extension \(F/k\), put
\[
 e_F=(R(F))_{R\in\LL},\qquad
 \T=\{e_F:F/k\}\subseteq\{0,1\}^{\LL}.
\]
We call \(e_F\) the \emph{type} of \(F\). Use the product topology with discrete coordinates and the coordinatewise order. An embedding \(F\hookrightarrow E\) over \(k\) implies \(e_F\le e_E\). This order is defined by implications between answers and requires no embedding of chosen representatives. Write \([P]=\{x:x(P)=1\}\). Its elements are the \(P\)-positive types. Each \([P]\) is clopen and upper.

The space \(\T\) is compact. Indeed, a point in its closure gives a finitely satisfiable set of sentences, using the field axioms, the diagram of \(k\) and the indicated existential sentences or their negations. First-order compactness \cite{Marker} realizes the point in a field. Thus \(\T\) is closed in the compact cube. The order is closed as well. The separation argument below is the elementary form of ordered separation in Priestley duality \cite{Priestley}. It uses only compactness and the coordinates of the product.

For \(P\ne0\) put \(\MM(P)=\{m\in[P]:\forall x\in[P],\ x\le m\Rightarrow x=m\}\). Every \(x\in[P]\) lies above a member of \(\MM(P)\). Indeed the lower sections of a chain below \(x\), intersected with \([P]\) and the lower section of \(x\), are closed and have the finite intersection property. Apply compactness and Zorn's lemma. For such a minimal positive type \(m\), define its \emph{rank} by
\[
 \lambda(m)=\min\{\trd_k F:F/k\ \text{finitely generated},\ e_F=m\}.
\]
This set of degrees is nonempty. Given \(P=P_X\) and \(e_E=m\), choose an \(E\)-point of \(X\) with image \(x\). Then \(e_{\kappa(x)}\le m\) is positive, so it equals \(m\). In particular \(\lambda(m)\le\dim X\).

\begin{prop}[Dimension from minimal types]\label{rank}
One has \(d(P)=\max_{m\in\MM(P)}\lambda(m)\).
\end{prop}
\begin{proof}
The preceding bound gives one inequality and existence of the maximum. For each \(m\), take a representative \(F_m\) attaining its rank. An \(F_m\)-point of \(X\) extends to a morphism \(O_m\to X\) on a nonempty open of an integral model of \(F_m\) of dimension \(\lambda(m)\). The clopen sets \([P_{O_m}]\) cover all of \([P]\), since they are upper and cover every minimal positive type. A finite subcover gives the reverse inequality by disjoint union. Compactness was used on \([P]\) itself.
\end{proof}

\begin{prop}[Closure test]\label{closure}
Put \(A_t(P)=\{e_F:P(F)=1,\ F/k\text{ finitely generated},\ \trd_k F\le t\}\). Then
\[
 \gamma(P)=\min\{t\in\Z_{\ge0}:\MM(P)\subseteq\ol{A_t(P)}\}\le d(P).
\]
\end{prop}
\begin{proof}
It suffices to test finitely generated fields. Any point witnessing \(P\) descends to the field generated by its coordinates in an affine chart, and a positive answer for \(Q\) ascends. If the closure contains all minimal positive types, every competitor passing these tests has \([Q]\) closed and upper, hence contains all of \([P]\).

Conversely take \(m\in\MM(P)\setminus\ol{A_t(P)}\). For each \(x\in\ol{A_t(P)}\subseteq[P]\) we have \(x\nleq m\) by minimality. Choose a coordinate \(R_x\) true at \(x\) and false at \(m\). Finitely many of the sets \([R_x]\) cover the closure. Intersect their union with \([P]\). The result is the spectrum of a finite disjunction conjoined with \(P\), strictly smaller than \(P\) and positive on all the required tests. The empty disjunction is allowed. At \(t=d(P)\) every minimal positive type is already in \(A_t(P)\) by Proposition~\ref{rank}.
\end{proof}

\subsection{What information do large fields supply?}
Assume from now on that \(k\) is a number field. Write \(H(P)(K)=P(K((z)))\). This is the least spectrum above \(P\) admitting a proper presentation. To see this, stratify a presentation into smooth integral quasi-projective pieces and take smooth projective compactifications by resolution \cite{Hir}. For each piece \(U\) with compactification \(V\), properness gives \(P_U(K((z)))\le P_V(K)\). Conversely, at a \(K\)-point of \(V\) a formal arc can be chosen with generic point in \(U\). For a point \(v\) on the boundary take a nonzero element of its ideal in \(\mathcal O_{V_K,v}\). Such an element exists since the open remains dense after base change. In completed smooth coordinates choose a line on which its lowest nonzero homogeneous part does not vanish, using infinitude of \(K\). Restriction to the line gives a map to \(K[[z]]\) on which this element stays nonzero. The constant arc suffices inside \(U\). Thus the union of the compactifications presents \(H(P)\). Proper spectra are fixed by \(H\), which proves leastness. We call \(H(P)\) the \emph{proper hull}.

A field is \emph{large} if every smooth geometrically integral curve over it with a rational point has infinitely many. By Pop's characterization \cite[Proposition~1.1]{PopLarge}, a large field \(L\) is existentially closed in \(L((z))\), so \(H(P)(L)=P(L)\). Also, every \(K((z))\) is large since it is nontrivially henselian \cite[\S1]{PP}. Hence
\begin{equation}\label{large}
 H(Q)=H(P)\quad\Longleftrightarrow\quad
 Q(L)=P(L)\quad\text{for every large field }L\text{ containing }k .
\end{equation}
Here largeness is a property of the field \(L\) itself.

\begin{lemma}\label{curveavoid}
For each finitely generated \(F/k\) there is a smooth open curve \(U/k\) with \(U(F)=\ee\) and \(H(P_U)=1\).
\end{lemma}
\begin{proof}
Let \(k_0\) be the algebraic closure of \(k\) in \(F\), a number field. Take a smooth projective model \(V/k_0\) of \(F\). Choose a smooth projective geometrically integral curve \(C/k\) with a \(k\)-point and genus at least two exceeding \(h^0(V,\Omega^1_{V/k_0})\). For instance one can use hyperelliptic curves with a rational branch point. A nonconstant rational map \(V\dashrightarrow C_{k_0}\) would inject regular one-forms by pullback. Indeed it is dominant and separable, and pullbacks extend in codimension one by properness and then everywhere by smoothness. Thus \(C(F)=C(k_0)\), a finite set by Faltings \cite{Faltings}. Remove the images of its points on \(C\). The remaining open \(U\) has the asserted properties since \(P_C=1\).
\end{proof}

\begin{cor}\label{samehull}
The depth is unchanged when competitors must agree on every large field extension of \(k\), or equivalently must have hull \(H(P)\).
\end{cor}
\begin{proof}
If \(Q<P\) passes the given tests, take a finitely generated \(F\) with \(P(F)=1\), \(Q(F)=0\), by descent. For \(U\) as in Lemma~\ref{curveavoid}, the spectrum \(Q\vee(P\wedge P_U)\) still fails at \(F\), passes the tests, and has hull \(H(P)\) by evaluation on Laurent series fields. Now apply \eqref{large}.
\end{proof}

\begin{remark}
The competitor in Corollary~\ref{samehull} need not be proper. Two proper spectra having the same hull are already equal.
\end{remark}

\section{Separation by a quadratic form}\label{separation}

Fix a finitely generated field \(F/k\) with constant field \(k_0\) and \(a=\trd_k F>0\). For a finite extension \(E/k_0\), \(F_E=F\otimes_{k_0}E\) is a field by regularity. Throughout the construction, including condition~\eqref{condition}, we require \(\sqrt{-1}\in E\). This choice removes all real places from the cohomological argument, even when \(k\) has real places.

Write \(\pf{b_1,\ldots,b_j}=\bigotimes_{i=1}^j\langle1,-b_i\rangle\), with empty product \(\langle1\rangle\). Given \(u,\pi\in E^\times\), let \(q=\pf{u,\pi}\). For \(t_1,\ldots,t_a\in F_E^\times\) consider
\begin{equation}\label{pair}
 \Phi=q\otimes\pf{t_1,\ldots,t_a},\qquad
 \Psi=(q\otimes\pf{t_1,\ldots,t_{a-1}})\perp\langle-t_a\rangle .
\end{equation}
Since the first tensor block represents \(1\), the second form is a subform of the first. It has dimension \(2^{a+1}+1\).

\begin{lemma}[Vanishing below the threshold]\label{vanish}
Let \(E\) be a number field containing \(\sqrt{-1}\). If \(K/E\) has \(\trd_E K<a\), then for any nonzero parameters in \(K\) the first form in \eqref{pair} is hyperbolic and the second is isotropic.
\end{lemma}
\begin{proof}
The isotropy of \(\Phi\) also follows directly from \cite[Proposition~A.3]{Uniform} with \(a+1\) binary Pfister factors and a final binary form. We give the dimension argument to make the threshold explicit. Descend the parameters to a finitely generated field, still denoted by \(K\). Since \(E\) is totally imaginary,
\[
 \operatorname{cd}_2 K\le 2+\trd_E K<a+2
\]
by the cohomological dimension bounds in \cite[Chapters I and II]{GC}. Write \(r=a+2\) and \(I\) for the fundamental ideal of the Witt ring. The norm residue and graded Witt ring isomorphisms \cite{Voe,OVV} give
\(I^r/I^{r+1}\simeq H^r(K,\mu_2^{\otimes r})=0\).
Thus \([\Phi]\in I^{r+1}\). Its anisotropic part has dimension at most \(2^r\), so the Arason--Pfister dimension theorem \cite{Lam} makes it zero. Thus \(\Phi\) is hyperbolic, and the subspace of \(\Psi\) meets a maximal totally isotropic subspace nontrivially since \(\dim\Psi>2^{r-1}\).
\end{proof}

For a \(k_0\)-embedding \(\sigma:F\hookrightarrow F\) write \(\sigma_E=\sigma\otimes1\). Our sufficient condition is the existence of \(E,u,\pi,t_i\) as above with
\begin{equation}\label{condition}
 \sigma_E(\Phi)\text{ anisotropic over }F_E
 \quad\text{for every }k_0\text{-embedding }\sigma:F\hookrightarrow F .
\end{equation}
For a fixed choice of form and each \(\sigma\) it suffices to verify this for some positive iterate. A nontrivial zero can be carried forward by applying powers of \(\sigma_E\).

\begin{theorem}[Separation of a minimal positive type]\label{sep}
Suppose \(e_F\in\MM(P)\), \(\lambda(e_F)=a\) and \eqref{condition} holds. There exists \(Q<P\) with \(Q(F)=0\), \(H(Q)=H(P)\), and \(Q(K)=P(K)\) for all \(\trd_k K<a\). In particular \(\gamma(P)\ge a\).

If \(W/k_0\) is smooth projective geometrically integral with \(k_0(W)=F\) and every rational self-map over \(k\) is dominant, then \eqref{condition} gives a proper spectrum strictly below \(P_W\) agreeing below \(a\). Here \(W\) is viewed as a \(k\)-scheme. This second assertion drops the requirement of equal hulls and does not assume minimality of \(e_F\). In this case \(\gamma(P_W)=d(P_W)=a\).
\end{theorem}
\begin{proof}
Choose a smooth affine open model \(O/k_0\) of \(F\) mapping over \(k\) to a presentation of \(P\). Shrink it so that the \(t_i\) are units on \(O_E\), removing the image of the zeros and poles under the finite projection and taking a smaller affine open if needed. Let \(Z\to O_E\) be the projective quadric of \(\Psi\) and form the relative Weil restriction
\[
 T=\operatorname{Res}_{O_E/O}Z\longrightarrow O.
\]
This exists since \(Z\) is projective over the affine \(O_E\) and the base change is finite \'etale \cite[\S7.6, Theorem~4]{BLR}. Over any \(O\)-point with field \(K\), a lift requires a point on the quadric over \emph{each} factor of \(K\otimes_{k_0}E\), where the \(k_0\)-structure is given by the point. If \(\trd_k K<a\), every factor satisfies Lemma~\ref{vanish}, so the lift exists.

Every \(k\)-morphism \(\Spec F\to O\) has generic image. Otherwise its residue field would be a positive subfield of \(F\) of smaller transcendence degree. Its type would equal \(e_F\) by minimality, contradicting the rank. Thus each such point induces a \(k\)-embedding \(\tau:F\hookrightarrow F\). If a lift existed, composing the lifted point with a power of \(\tau\) on coordinates would yield a lift over a positive iterate \(\sigma=\tau^j\) fixing \(k_0\), since \(\tau\) acts on \(k_0\) by an automorphism of finite order. In fact, on an affine chart containing the image of the lifted point, postcompose its ring map to \(F\) by \(\tau^{j-1}\). This restricts to \(\tau^j\) on the function field of \(O\). The base algebra for the new point is \(F_E\). The evaluation on the functions of \(O_E\) is induced by \(x\otimes c\mapsto\sigma(x)\otimes c\). The lift would give a nontrivial zero of \(\sigma_E(\Psi)\), contradicting \eqref{condition}.

The clopen neighborhood \([P_O]\setminus[P_T]\) of \(e_F\) therefore misses \(A_{a-1}(P)\). For clarity, one can realize the separation in Proposition~\ref{closure} as follows. Every type in the compact set \([P]\setminus[P_O]\) has a true coordinate false at \(e_F\), by minimality. A finite subcover and conjunction with \(P\) give a spectrum \(R\le P\) true throughout this set and false at \(e_F\). With \(U\) from Lemma~\ref{curveavoid} take
\[
 Q=R\vee P_T\vee(P\wedge P_U).
\]
All terms are below \(P\) and false at \(F\). The first two cover every required low-degree test, and the last term ensures \(H(Q)=H(P)\).

For the separate proper assertion start afresh with an affine open \(O\subseteq W\) over which the parameters are units after extension to \(E\). Every \(F\)-point of \(W\) determines a rational \(k\)-self-map of \(W\), so the generic-image assertion follows from dominance. Thus \(T(F)=\ee\) by the same evaluation argument. The morphism \(T\to O\) is projective, as can also be seen after a Galois splitting extension by the Segre embedding of the product of conjugate quadrics with its permutation descent data. After shrinking the affine base if necessary, embed \(T\) in \(O\times\PP^N\). Take its closure in \(W\times\PP^N\) and adjoin \(W\setminus O\) as a disjoint reduced summand. This proper scheme maps to \(W\) and gives every required lower-degree answer. Any \(F\)-point would project to the generic point of \(W\), where there is no lift. This proves the lower bound, and \(W\) gives the upper bound.
\end{proof}

\subsection{Local parameters and odd degrees}
Let \(L\) be a finite extension of \(\Q_\ell\) with \(\ell\) odd, and let \(E\) be a number field dense in \(L\) and containing \(\sqrt{-1}\). Choose \(u,\pi\in E\) with \(u\) a unit of nonsquare residue and \(\pi\) a uniformizer. In any finite odd-degree extension \(L'/L\), the residue degree and ramification index are odd. Thus \(q=\pf{u,\pi}\) stays anisotropic. Indeed every nonzero value of \(\langle1,-u\rangle\) has even valuation, whereas \(\pi\) has odd valuation.

\begin{lemma}[Parameters at marked points]\label{params}
On a smooth geometrically integral \(a\)-fold \(X/E\), choose finitely many points in \(X(\ol L)\) algebraic over \(E\), contained in a common affine open. There exist \(t_1,\ldots,t_a\in E(X)^\times\) giving regular parameters at all of them after base change. If \(g:V\to X_L\) is \'etale at a point \(x\) rational over a finite odd-degree extension \(L'/L\) and mapping to a marked point, then \(g^*\Phi\) is anisotropic over \(L(V)\), for \(V\) geometrically integral over \(L\).
\end{lemma}
\begin{proof}
We use the local argument of \cite[Lemma~A.5]{Uniform} simultaneously at finitely many points. Take the underlying closed points over \(E\) and prescribe bases of their cotangent spaces by the Chinese remainder theorem modulo squares of the maximal ideals. Separability preserves the parameters at geometric points. Pass to \(L'\) and let \(\tilde x\in V_{L'}(L')\) be the resulting rational point. By \'etaleness,
\[
 \widehat{\mathcal O}_{V_{L'},\tilde x}\simeq L'[[g^*t_1,\ldots,g^*t_a]] .
\]
Embed its fraction field in an iterated Laurent series field. If \(\varphi\) is anisotropic over a residue field, its constant lift has only even valuations on nonzero values, by reducing after division by a lowest coordinate power. Thus \(\varphi\otimes\langle1,-z\rangle\) is anisotropic over the Laurent series field in \(z\). Apply this successively starting with \(q\), and restrict back to \(L(V)\).
\end{proof}

\begin{cor}[Odd degrees]\label{odd}
If \([F:\sigma(F)]\) is odd for every \(k_0\)-embedding \(\sigma:F\hookrightarrow F\), then \eqref{condition} holds. In particular a smooth projective geometrically integral \(W/k\) of positive dimension \(a\) whose rational self-maps are all dominant of odd degree satisfies \(\gamma(P_W)=d(P_W)=a\).
\end{cor}
\begin{proof}
Choose a finite extension \(E/k_0\) containing \(\sqrt{-1}\) over which a smooth model has a point, and take a completion \(L\) of \(E\) of odd residue characteristic. Apply Lemma~\ref{params} to the identity at that point. This gives anisotropy over \(F_E\). Base change preserves the degree of a dominant generically finite map between geometrically integral varieties. Springer's odd-degree theorem \cite{Lam} applied to \(F_E/\sigma_E(F_E)\) gives \eqref{condition}. Now use Theorem~\ref{sep}.
\end{proof}

\section{Finite sets of targets for translated isogenies}\label{local}

Every positive-dimensional abelian variety has self-maps of even degree, so the argument of Corollary~\ref{odd} alone cannot handle it. Instead we use odd degrees for the fields of definition of individual source points. In this section \(L/\Q_\ell\) is finite, \(\ell\) is odd, \(H_2\) is a Sylow pro-\(2\) subgroup of \(\Gal(\ol L/L)\), and \(S=\ol L^{H_2}\). Every finite intermediate extension of \(S/L\) has odd degree, by passage to finite Galois quotients. Every finite extension of \(S\) in \(\ol L\) has degree a power of two. A point is called algebraic here if its coordinates are algebraic over \(\Q\) on a variety defined over a number field.

\begin{lemma}[Uniform enlargement]\label{absorb}
For any \(M\ge1\) one can take a finite Galois extension \(L'/L\) such that \(S'=SL'\) is a Sylow fixed field of the same kind over \(L'\) and contains every extension of \(S\) in \(\ol L\) of degree at most \(M\).
\end{lemma}
\begin{proof}
The image of \(H_2\) in the residue Galois group is procyclic. The intersection of \(H_2\) with inertia embeds in tame inertia since wild inertia is pro-\(\ell\), and the pro-\(2\) part of tame inertia is procyclic \cite{LF}. Hence \(H_2\) is topologically generated by at most two elements. The actions on cosets of subgroups of index at most \(M\) therefore give only finitely many possibilities. The intersection of all such open subgroups contains \(H_2\cap N\) for some open normal subgroup \(N\) of \(\Gal(\ol L/L)\), by the subspace topology. The latter intersection is a Sylow pro-\(2\) subgroup of \(N\), as follows from the finite Sylow theorems. Take \(L'=\ol L^N\).
\end{proof}

\begin{lemma}[A finite set meeting every image]\label{targets}
Let \(A/S\) be an abelian variety defined over a number field in \(S\). In any prescribed dense open of \(A\) there is a finite set of algebraic \(S\)-points meeting the image on \(S\)-points of every morphism
\[
 h:B\longrightarrow A,\qquad h(z)=c+\rho(z)
\]
where \(B/S\) is an abelian variety, \(c\in A(S)\) and \(\rho\) is an \(S\)-isogeny. The smallest possible size of such a set is exactly
\[
                  |A(S)[2^\infty]|.
\]
This minimum concerns all translated isogenies in the statement. No good reduction assumption is needed.
\end{lemma}
\begin{proof}
\hd{A uniform bound on torsion}
Choose a finite intermediate local field \(M\subset S\) containing the coefficients of a model of \(A\), and set \(M_2=M(A[2])\). If \(j\ge1\) and \(t\in A(S)[2^j]\), the extension \(M(t)/M\) has odd degree. The degree of \(M_2(t)/M_2\) divides this odd degree since \(M_2/M\) is Galois. It is also a power of two, since the kernel of reduction
\(\operatorname{GL}_{2\dim A}(\Z/2^j)\to\operatorname{GL}_{2\dim A}(\FF_2)\)
is a \(2\)-group. Thus \(t\in A(M_2)\). By Mattuck's theorem \cite[Theorem~7]{Mattuck}, the latter group has a torsion-free open subgroup of finite index. Hence \(T=A(S)[2^\infty]\) is finite.

\hd{A common subgroup of the images}
Choose \(b\ge0\) with \(2^bT=0\). For each finite layer \(M'/M\) in \(S\), \(G=A(M')\) has a finite-index open subgroup \(V\) isomorphic to the additive group of \(\mathcal O_{M'}^{\dim A}\), again by Mattuck. Multiplication by two is bijective on \(V\). Thus \(G[2^\infty]\to(G/V)[2^\infty]\) is an isomorphism. To lift a class killed by \(2^j\), subtract from a representative the unique element of \(V\) with the same \(2^j\)-multiple. It follows that
\[
 G=G[2^\infty]\oplus 2^bG,\qquad [2]:2^bG\xrightarrow{\sim}2^bG .
\]
Indeed \(2^bG\) contains \(V\) and maps onto the odd part of the finite quotient. Taking the union gives \(A(S)=T\oplus D\), with \(D=2^b A(S)\) divisible by two. Multiplication by any odd integer is surjective on \(A(S)\), since its finite \'etale fibers have odd cardinality and a pro-\(2\) group acting on such a set has a fixed point. Thus \(D\) is divisible. For any \(\rho\) there is an isogeny in the opposite direction with composite \([n]\) for some \(n>0\) \cite{Milne}. Consequently \(\rho(B(S))\) contains \(D\).

\hd{Algebraic representatives and optimality}
Every coset of \(D\) has a representative in \(T\), algebraic over the defining number field. Algebraic \(S\)-points are Zariski dense in \(A\). Indeed in a finite local layer of definition take an \'etale coordinate chart defined over the number field sending the identity to zero. The local inverse function theorem lifts sufficiently small rational coordinate tuples to algebraic points, since the fibers are quasi-finite. Such tuples are Zariski dense. The same density holds after multiplication by \(2^b\) and translation by any member of \(T\). Choose one algebraic representative in the prescribed open from each coset. Every translated image contains an entire coset. Conversely, already for \(B=A\) and \(\rho=[2^b]\), the images as \(c\) varies are precisely the \(|T|\) disjoint cosets of \(D\). A set meeting them all must have at least \(|T|\) points.
\end{proof}

\begin{example}[A genus-one curve]\label{genusone}
Let \(F=k_0(C)\) with \(C/k_0\) of genus one, smooth projective and geometrically integral. Enlarge the constants by a number field over which \(C\) has a point and which contains \(\sqrt{-1}\), and take a completion \(L\) of odd residue characteristic. All dominant self-maps become translations of isogenies. Lemma~\ref{targets} gives finitely many algebraic targets on the elliptic curve. Each map is \'etale at an \(S\)-point over one target. Each such source lies in a finite odd-degree extension of \(L\). Lemma~\ref{params} at the targets now proves \eqref{condition}, even if the isogeny after base change is multiplication by two. A common affine open containing finitely many closed points exists on any quasi-projective variety over an infinite field, by choosing a hypersurface containing the boundary and avoiding the points.
\end{example}

\section{Recovery along a tower of fields}\label{tower}

Let \(k_0\) again be the constant field of \(F/k\). A smooth projective geometrically integral variety has \emph{maximal Albanese dimension} if the image of its Albanese morphism has the same dimension as the variety. We use the Albanese torsor when no base point is available.

\begin{theorem}[Tower criterion]\label{towerthm}
Suppose \(e_F\in\MM(P)\), \(a=\trd_k F=\lambda(e_F)>0\). Consider a tower of finitely generated fields
\[
 k_0\subseteq K_0\subseteq K_1\subseteq\cdots\subseteq K_s\subseteq F .
\]
For every \(k_0\)-embedding of \(F\) into itself assume that some positive iterate carries each \(K_i\) into itself. The iterate may depend on the embedding. Assume also the following conditions.
\begin{enumerate}
\item The iterate can always be chosen to fix \(K_0\) pointwise, or \(K_0\) has a smooth projective model of maximal Albanese dimension over \(k_0\).
\item For \(1\le i\le s\), either \(K_i/K_{i-1}\) is finite, or it has a smooth projective geometrically integral model over \(K_{i-1}\) admitting, over an algebraic closure, a finite \'etale surjection from an abelian variety.
\item Either \(F=K_s\), or \(F/K_s\) has a smooth projective geometrically integral model of general type or a smooth projective conic as model.
\end{enumerate}
Then \eqref{condition} holds, so \(\gamma(P)\ge a\), with equality if \(a=d(P)\).
\end{theorem}

All maps at different levels must come from the \emph{same} iterate for a given embedding. The original embedding need not preserve the individual fields. No uniform bound on the degrees of the self-maps is assumed. We first reduce the initial field to the fixed case. We then pass a finite set of targets up the tower. The last fiber, if present, is treated at its generic point.

\subsection{The initial field}
If the base is already fixed, skip this reduction. Otherwise let \(X_0/k_0\) be a smooth projective model of \(K_0\) of maximal Albanese dimension. Let \(Z\) be its image in its Albanese torsor, \(A\) the Albanese variety, \(B=\operatorname{Stab}_A(Z)^0\), and \(\bar Z\) the image in the quotient torsor by \(B\). Then
\[
 k_0(\bar Z)\subseteq k_0(Z)\subseteq K_0
\]
has first step the function field of a torsor under \(B\) over \(k_0(\bar Z)\), and second step finite. Indeed \(Z\) is a union of whole \(B\)-cosets and the Albanese map is generically finite onto its image. Repeated fields can be omitted.

Each induced dominant rational self-map of \(X_0\) acts on the torsor by an affine map preserving \(Z\) and carrying it onto itself, by extension of rational maps to abelian varieties \cite[Theorem~3.1]{Milne} and the universal property of the Albanese torsor \cite[Theorems~1.2, 4.1 and Lemma~4.3]{ACV}. Its linear part is surjective since the differences of points of \(Z\) generate \(A\). The resulting isogeny takes \(B\) into \(B\) since the affine map preserves \(Z\), and onto \(B\) by equality of dimensions. After embedding into \(\mathbb C\) and trivializing the torsor, the theorem of Krieger and Reschke \cite[Theorem~1.2]{KRalb} shows that an iterate fixes each \(B\)-coset in \(Z\) setwise. The equality on the quotient descends to \(k_0\). Thus we may start with \(k_0(\bar Z)\) fixed and insert the two indicated steps. Passing to further powers preserves all earlier field inclusions.

\subsection{Models and open sets}
Use smooth quasi-projective \(k_0\)-models \(X_i\) of the successive fields, starting with a model of the fixed field. A finite step is finite \'etale after shrinking the base. A positive-dimensional step is represented over a dense open by a smooth projective family \(p_i:X_i\to X_{i-1}\) with geometrically integral fibers. After a finite \'etale base change \(B_i\to X_{i-1}\) of degree \(b_i\) there is a finite \'etale surjection
\[
 \pi_i:\mathcal A_i\longrightarrow X_i\times_{X_{i-1}} B_i
\]
of degree \(N_i\) from an abelian scheme. Indeed the geometric cover and its group data are defined over a finite extension of the base function field, and all these data spread out after shrinking. If there is a final fiber as in (iii), spread it out over a dense open of \(X_s\) as well.

Choose dense opens \(U_i\subseteq X_i\) working downwards from the top, so the next family is defined over \(U_i\). At a finite step require the full inverse image of \(U_{i-1}\) to lie in \(U_i\), by finiteness. At a positive-dimensional step require \(U_i\) to meet every geometric fiber over \(U_{i-1}\). We impose one further uniform condition on that step.

\begin{lemma}[Avoiding the complement of an open]\label{translate}
After shrinking \(U_{i-1}\) there is \(r_i\ge2\) such that for every geometric fiber \(A_x\) of \(\mathcal A_i\) above this open and every \(z\in A_x\), some \(t\in A_x[r_i]\) satisfies
\[
 \pi_x([N_i!](z+t))\in U_i ,
\]
where \(\pi_x\) is the fiber cover and the projection to \(X_i\) is understood.
\end{lemma}
\begin{proof}
Take the inverse image \(V\) of \(U_i\) under \(\pi_i\circ[N_i!]\) followed by projection. On the geometric generic fiber the torsion translates of \(V\) cover the abelian variety, by Zariski density of torsion (also immediate over \(\mathbb C\)). By quasi-compactness finitely many suffice. Take a common multiple \(r_i\) of their orders, using all generic sheets. The locus reached by translating \(V\) by \(\mathcal A_i[r_i]\) is open because this torsion scheme is finite \'etale and the translation map from \(V\times_{B_i}\mathcal A_i[r_i]\) is \'etale. The closed complement has closed image on \(X_{i-1}\) by properness of the abelian scheme and finiteness of the base change. This image misses the generic point. Remove it.
\end{proof}

\subsection{Passing targets from the base to the total space}
Take a completion of \(k_0\) of odd residue characteristic, enlarged to a finite local field \(L\) containing \(\sqrt{-1}\) and the coordinates of one algebraic point in \(U_0\). Such a point exists after a finite extension. Use \(S\) as in Section~\ref{local}. For each embedding take the iterate fixed above and let \(f_i:X_i\dashrightarrow X_i\) be its induced dominant maps. They commute rationally with the projections.

At level \(i\) we seek a finite set \(\mathcal T_i\subset U_i(S)\) of algebraic points such that
\begin{equation}\label{ind}
 \forall f_i\quad\exists x\in U_i(S)\quad
  f_i\text{ is defined and \'etale at }x,\qquad f_i(x)\in\mathcal T_i .
\end{equation}
The set \(\mathcal T_i\) is independent of the map. Both \(x\) and its image in this set may vary. At level zero the chosen point gives a singleton since the base is fixed. Each step allows one enlargement \(L,S\longrightarrow L',S'\) as in Lemma~\ref{absorb}, uniform in the maps. Prior source points remain available in \(S'\).

\hd{Finite steps}
Include all points above each target \(y\). By Lemma~\ref{absorb}, one enlargement with bound the degree of the cover supplies these points as well as a point above each possible source \(x\). The rational lift extends near this source. Locally the target coordinates are integral over the base, so their rational pullbacks belong to the normal local ring of the source. Both projections are \'etale and the base map is \'etale there. The lift is thus \'etale and takes the lifted point into the list.

\hd{Extension and surjectivity on the fibers}
At a positive-dimensional step fix a source \(x\) on the base with target \(y\). Restrict the base to an open \(V\) containing \(x\) on which the base map \(f_{i-1}\) is defined and has values in the open of the target family. The map to be studied over \(V\) is
\[
 (p_i,f_i): X_i|_V\dashrightarrow
 Y=V\times_{f_{i-1},X_{i-1},p_i}X_i .
\]
The target is projective over \(V\), and its geometric fibers contain no rational curves. Indeed a map from \(\PP^1\) lifts through a finite \'etale abelian cover, since \(\PP^1\) has trivial geometric fundamental group, and a map from it to an abelian variety is constant.

Resolve the rational map over \(V\) by blowups in smooth centers \cite{Hir}. Each geometric fiber of the last blowup is a projective space that maps into one fiber of \(Y/V\), hence to a point. The map descends through this blowup. Indeed the reduced graph downstairs is proper and quasi-finite over the smooth source, hence finite and birational over a normal scheme and therefore isomorphic to it. Repeat to obtain a morphism on \(X_i|_V\).

The scheme \(Y\) is integral since it is smooth with geometrically integral fibers over the integral base \(V\). It has the same dimension as \(X_i|_V\). The morphism to \(Y\) is dominant since its composite with the second projection is dominant. It is proper since the source is proper over \(V\) and the target separated over \(V\). It is therefore surjective, and remains so on every fiber. In particular \(g:(X_i)_x\to(X_i)_y\) is surjective.

\hd{Lifting the fiber map}
Choose sheets over \(x,y\) and write their covers as \(\pi_x:A_x\to(X_i)_x\) and \(\pi_y:A_y\to(X_i)_y\). With \(N=N_i\) there is a lift
\begin{equation}\label{lift}
 \pi_y h=g\pi_x[N!],\qquad h:A_x\longrightarrow A_y .
\end{equation}
Indeed over an algebraic closure pull back the degree-\(N\) cover by \(g\pi_x\). Its monodromy is a permutation representation of the geometric fundamental group of \(A_x\). In characteristic zero this group is \(\widehat{\Z}^{2\dim A_x}\), on which \([N!]\) acts by multiplication by \(N!\), by comparison with complex tori \cite{SGA,Milne}. The pullback becomes trivial since every permutation of \(N\) letters has order dividing \(N!\). After the sheets have been chosen, evaluation at the origin identifies the geometric lifts, Galois-equivariantly, with the \(N\) geometric points above \(g\pi_x(0)\). Indeed the source is geometrically connected and a section of the trivialized cover is determined by its value at the origin. A lift therefore descends to an extension of degree at most \(N\), independently of \(\deg g\). Dominance and rigidity give \(h=c+\rho\) for an isogeny \(\rho:A_x\to A_y\).

\hd{One enlargement and a finite list}
Put \(r=r_i\) and \(g_i=\dim A_x\). The degree over \(S\) required for both sheets, a lift and all the \(r\)-torsion on both sides is at most
\[
 b_i^2 N\,|\operatorname{GL}_{2g_i}(\Z/r)|^2 .
\]
Use Lemma~\ref{absorb} once with this bound. Now apply Lemma~\ref{targets} over the enlarged \(S'\), separately to each of the finitely many target sheets. Choose the representatives \(w\) so that \(\pi_y(w+t')\) lies in \(U_i\) for every \(t'\in A_y[r]\). This is a finite intersection of dense open conditions. Include all these projected translates in the target list. They are algebraic since the old targets, the sheets, the representatives and the torsion points are algebraic.

For the lift in \eqref{lift} there is \(z\in A_x(S')\) with \(h(z)=w\) for one representative. Lemma~\ref{translate} supplies \(t\in A_x[r](S')\) such that \(x'=\pi_x([N!](z+t))\) belongs to \(U_i\). Its image is \(\pi_y(w+\rho(t))\), a target on the list. Equation~\eqref{lift} shows that \(g\) is \'etale at \(x'\), since the covers, the multiplication map and the translated isogeny are \'etale in characteristic zero. The tangent exact sequences of the smooth projections, together with \'etaleness of \(f_{i-1}\) at \(x\), give \'etaleness of \(f_i\) at \(x'\). This establishes \eqref{ind} at the next level.

\subsection{The final field}
\begin{proof}[Completion of the proof of Theorem~\ref{towerthm}]
When \(F=K_s\), the preceding list already gives the required marked points. Otherwise let \(p:X\to U_s\) be the family for the last step. For each target \(y\) mark one algebraic point on \(X_y\). Enlarge \(L\) by a finite Galois extension to contain the coordinates of these finitely many points and targets, replacing \(S\) by the compositum as before. All earlier sources still belong to the new \(S\).

For the map \(f_s\) on the base, pull the target family back along \(f_s\), working on the open where it is defined with values in \(U_s\). Denote the resulting total space by \(X'\). The rational self-map of \(X\) induced by the same chosen iterate as \(f_s\) factors through it as
\[
 X\dashrightarrow X'\longrightarrow X .
\]
The first arrow is dominant and generically finite, since the composite is dominant and all dimensions agree. The total space \(X'\) is geometrically integral by smoothness and geometric integrality of the fibers over a geometrically integral base. The second arrow is a base change of \(f_s\), so it is \'etale at the pair consisting of the chosen source \(x\) over \(y\) and the mark on \(X_y\). This pair is defined over a finite odd-degree extension of \(L\).

We claim the first arrow has odd degree. Work on the generic fibers over \(K_s\), before any local extension.
\begin{enumerate}
\item In the general type case the target is the base change of the original generic fiber by the field embedding induced by \(f_s\). The two fibers thus have equal plurigenera by base change for global sections. For large divisible \(m\) the complete \(m\)-canonical maps are birational onto their images. Pullback of pluricanonical sections under the dominant rational map is injective by separability and extends by regularity in codimension one. Hence it is an isomorphism by the equality of dimensions. The two pluricanonical images are projectively identified, so the first arrow is birational.
\item In the conic case the \emph{pulled-back target} cannot be split. Otherwise its dense set of \(K_s\)-points meets the inverse image of an open of \(X\) mapping to a presentation of \(P\). This inverse image is nonempty on the generic fiber by dominance. We would have \(P(K_s)=1\), contrary to minimality and rank since \(K_s\subset F\) has smaller transcendence degree. A morphism of smooth conics of degree \(e\) pulls the degree-one geometric Picard generator back to \(e\) times the generator. Naturality of the Picard--Brauer obstruction gives \([C_{\rm target}]=e[C_{\rm source}]\) in \(\Br(K_s)\) \cite[Theorem~5.4.10]{GS}. The left side is nonzero of order two and the source class is killed by two, so \(e\) is odd.
\end{enumerate}

\hd{One quadratic form for the entire family of maps}
After the last enlargement choose a number field \(E\subset L\) containing \(k_0,\sqrt{-1}\) and dense in the final \(L\). Such a field exists by approximating the minimal polynomial of a primitive element over the original completion by one over \(k_0\), then applying Hensel's and Krasner's lemmas \cite{LF}. Choose \(u,\pi\) for this pair \(E,L\) as in Section~\ref{separation}. Take the parameters of Lemma~\ref{params} at the finite list on the total model over \(E\). The marked points need only be algebraic over \(E\). The parameters vanish at the marks, whereas the quadric in Theorem~\ref{sep} is constructed on a different open where they are units. If \(F=K_s\), apply that lemma to the iterated self-map itself on its domain. Otherwise apply it to \(X'_L\to X_L\) at the indicated pair and then use Springer's theorem for the first arrow, whose odd degree is preserved by base change. No evaluation of the rational map on the last fiber is needed. Anisotropy over the local function field implies anisotropy over \(F_E\). The power observation following \eqref{condition} completes the proof.
\end{proof}

\subsection{Curves and pluricanonical images}
\begin{proof}[Proof of Theorem~\ref{overview}]
Propositions~\ref{rank} and~\ref{closure} and Corollary~\ref{samehull} establish the formulas and the hull assertion. For the equalities it suffices to treat a rank-\(d\) minimal positive type with representative \(F\) of transcendence degree \(d=d(P)>0\), since the zero-dimensional assertion follows from the upper bound. Part (iii) and the maximal Albanese case follow from Theorem~\ref{towerthm}.

If \(d=1\), take the smooth projective curve with function field \(F\) over \(k_0\). For genus at least two or genus zero use the final step of Theorem~\ref{towerthm} with \(K_s=k_0\). In genus zero a split conic is excluded by the rank argument in that proof. For genus one use Example~\ref{genusone} and Theorem~\ref{sep}.

Now suppose \(d\ge2\) and a smooth projective model \(X/k_0\) has Kodaira dimension at least \(d-1\). Choose a pluricanonical image of dimension \(\kappa(X)\) and let \(K_0\) be the relative algebraic closure of its function field in \(F\). By Nakayama--Zhang \cite[Theorem~A]{NZ}, applied over \(\mathbb C\), each dominant rational self-map induces an action of finite order on this image. The corresponding power fixes the ratios of sections over \(k_0\). A further power fixes \(K_0\) since the relative algebraic closure is finite over the field of ratios. If \(\kappa(X)=d\), then \(K_0=F\). Otherwise \(F/K_0\) is a regular function field of one variable. Its smooth projective curve is a conic, a genus-one curve geometrically covered by an abelian variety, or a curve of general type. The tower criterion applies in each case.
\end{proof}

\section{One arithmetic profile with every positive depth}\label{familysec}

We now work over \(\Q\). By the \emph{arithmetic profile} we mean the answers on all algebraic extensions of \(\Q\) and all algebraic extensions of each \(\Q_v\), with the place \(v\) allowed to be infinite. For a class \(\alpha\in\Br(\Q)[2]\) write \(C_\alpha\) for its smooth projective conic, with \(C_0=\PP^1\). We use the local invariant description of quaternion algebras \cite{Voight,GS}. Their ramification sets are precisely the finite even sets of places. Over a finite extension, each local invariant is multiplied by the local degree, and a class splits globally exactly when all local invariants vanish.

\begin{theorem}[A family with an explicit order]\label{family}
Fix \(t\ge1\). There are smooth sextic surfaces \(X_1,X_2,\ldots\) in \(\PP^3_\Q\) containing one fixed smooth conic \(C\), and a \(t\)-dimensional subspace \(U\subset\Br(\Q)[2]\) split at the real place, with the following properties. For finite nonempty \(I\subset\Z_{>0}\) and \(L\le U\) define
\[
 V_I=\prod_{i\in I}X_i,\qquad
 W_{I,L}=V_I\times\prod_{\alpha\in\mathcal B_L} C_\alpha,\qquad
 P_{I,L}=P_{W_{I,L}},
\]
where \(\mathcal B_L\) is any basis of \(L\). All \(P_{I,L}\) and \(P_{I,L}\wedge P_C\) have the arithmetic profile of \(P_C\). On arbitrary extensions,
\begin{align}
 P_{I,L}\le P_{J,M}&\quad\Longleftrightarrow\quad J\subseteq I,\ M\subseteq L,\label{order}\\
 \gamma(P_{I,L})=d(P_{I,L})&=2|I|+\dim_{\FF_2}L,\label{up}\\
 \gamma(P_{I,L}\wedge P_C)=d(P_{I,L}\wedge P_C)&=1+\dim_{\FF_2}L.\label{down}
\end{align}
All displayed spectra admit smooth projective geometrically integral presentations.
\end{theorem}

\subsection{Two conics on each surface}
Choose a set \(A\) of an odd number \(h\ge t+1\) of primes congruent to \(3\bmod4\), and put \(a_0=\prod_{\ell\in A}\ell\). Choose two further distinct primes \(p,q\equiv3\bmod4\) with the same Legendre symbols at every \(\ell\in A\). Such a pair exists by infinitude of these primes and finiteness of the sign patterns. Then \(b=pq\) is a square unit at every \(\ell\in A\). Put
\[
 R=x_0^2+x_1^2+a_0x_2^2+a_0 b x_3^2,\qquad
 C=\{R=x_3=0\},\qquad D=\{R=x_2=0\}.
\]
The classes of \(C,D\) are \((-1,-a_0)\) and \((-1,-a_0 b)\). Their ramification sets are respectively \(A\cup\{\infty\}\) and \(A\cup\{p,q,\infty\}\). Indeed at odd primes the nonsplit places are precisely those congruent to \(3\bmod4\) with odd valuation of the second slot. Both conics have no real point, and reciprocity excludes ramification at two. The space of two-torsion classes supported on \(A\) has dimension \(h-1\), since their ramification vectors have even parity and this is the only relation. Choose \(U\) in it of dimension \(t\).

\hd{Why introduce surfaces?}
Suppose a product of conics has the arithmetic profile of \(C\). At each place outside \(A\cup\{\infty\}\) the product already has a local point, so every factor splits there. All its classes thus belong to the \(h\)-dimensional space of even ramification vectors on \(A\cup\{\infty\}\). Selecting factors that form a basis of their span preserves the point spectrum over every field. Such products have \(d\le h\). Surfaces allow us to keep this same profile while escaping that bound.

\begin{lemma}[Smooth sextics]\label{sextic}
There exist infinitely many pairwise geometrically nonisomorphic smooth sextic surfaces \(X_i/\Q\) containing \(C\cup D\), with no real point and no point over any finite odd-degree extension of \(\Q_\ell\) for \(\ell\in A\).
\end{lemma}
\begin{proof}
Use the linear system of equations
\[
 F=RG+x_2x_3 H=0
\]
for quartic forms \(G,H\). Its projective dimension is \(2\cdot35-10-1=59\) since the only relations are multiples of the syzygy of the two coprime quadrics. Its base locus is \(C\cup D\). A general member is smooth outside the base locus by Bertini in characteristic zero. On the two conics away from their intersections the differentials of \(R\) and \(x_2x_3\) are independent, so it suffices that \(G,H\) have no common zero there. This holds for a general pair since simultaneous vanishing at a given point imposes two independent conditions on a one-dimensional locus. At the two geometric intersection points take \(G\ne0\), as \(dF=G\,dR\) there. Thus the smooth locus in the parameter space is a nonempty open. A smooth hypersurface in \(\PP^3\) is geometrically integral, since two distinct geometric hypersurface components would intersect and create singularities.

In the vector space of equations require strict real positivity away from the origin and the coefficientwise conditions
\begin{equation}\label{jets}
 F\equiv R^3\pmod{\ell^4}\quad(\ell\in A)
\end{equation}
over the corresponding local rings. These open conditions contain \(R^3\), so weak approximation gives a Zariski dense set of rational equations satisfying them. For a finite odd-degree extension of \(\Q_\ell\), take a normalized valuation \(v\), ramification index \(e\) and primitive integral coordinates. Write \(v_i=v(x_i)\) with \(v(0)=+\infty\). Both the residue degree and \(e\) are odd. Since \(-1\) is a nonsquare in the residue field and \(b\) is a square unit, the two binary blocks have valuations of opposite parity when finite. Thus
\[
 v(R)=\min\{2v_0,2v_1,e+2v_2,e+2v_3\}\le e .
\]
It follows that \(v(R^3)\le3e<4e\le v(F-R^3)\). This proves the local assertion.

Finally the canonical bundle of a smooth sextic surface \(X\) is \(\mathcal O_X(2)\) by adjunction. Its complete canonical embedding is the restriction of the quadratic Veronese embedding of \(\PP^3\), by the hypersurface sequence. The quadrics vanishing on the canonical image are exactly those containing the entire Veronese threefold, since their pullbacks have degree four. They cut out that threefold, as is also seen from the rank-one symmetric matrix equations. Thus a geometric isomorphism of two such surfaces extends via the canonical embeddings to an automorphism of the Veronese threefold and hence comes from \(\operatorname{PGL}_4\). Its orbit has dimension at most \(15\). At each stage the closures of finitely many previous orbits cannot cover the \(59\)-dimensional linear system. Avoid them and the singular locus using the density just proved.
\end{proof}

\begin{prop}[Agreement of arithmetic answers]\label{profile}
Every spectrum in Theorem~\ref{family} has the arithmetic profile of \(P_C\).
\end{prop}
\begin{proof}
Over a number field \(K\), a point on even one \(X_i\) excludes real places and forces each local degree above \(A\) to be even, by Lemma~\ref{sextic}. Thus \(C\) has a point. Conversely a point on \(C\) gives points on all \(X_i\) and forces splitting of every class in \(U\) by the local invariants. At a single place in \(A\), the existence of a point on a surface forces even local degree, and even local degree splits \(C\) and every class in \(U\). At infinity the surfaces and \(C\) have complex points but no real points. Away from \(A\cup\{\infty\}\) all the conics involved in \(P_{I,L}\) and \(C\) split already. Here \(D\) is auxiliary and imposes no condition. Passing to arbitrary algebraic extensions follows by descent of the finitely many coordinates of points to finite subextensions.
\end{proof}

\subsection{What the function fields detect}
For a geometrically integral \(W/\Q\) put
\[
 B(W)=\ker\bigl(\Br(\Q)[2]\longrightarrow\Br(\Q(W))[2]\bigr).
\]
We use Amitsur's kernel theorem for conics \cite[Theorem~5.4.1]{GS}. Over any field of characteristic zero the kernel on Brauer groups for the function field of a smooth conic is generated by its class.

\begin{lemma}[The surviving classes]\label{kernel}
One has \(B(V_I)=0\) and \(B(W_{I,L})=L\).
\end{lemma}
\begin{proof}
If a class splits over \(\Q(V_I)\), there is a rational map from \(V_I\) to its conic. The diagonal maps \(C,D\to V_I\) give points of the smooth \(V_I\) over \(\Q(C)\) and \(\Q(D)\). By Lang--Nishimura \cite{Poonen} the target conic has a point over both fields. Therefore the class belongs to
\(\langle[C]\rangle\cap\langle[D]\rangle=0\) by the distinct nonzero ramification vectors. This argument does not require the diagonal maps to meet the domain of the rational map.

Adjoining one conic function field at a time now gives \(B(W_{I,L})=L\). Indeed at each step the kernel over the preceding field is generated by the restriction of the newly adjoined class. Subtracting that constant class if necessary reduces the assertion to the preceding step.
\end{proof}

\begin{lemma}[Maps to a sextic factor]\label{maps}
A rational map over \(\Q\) from \(W_{I,L}\) to \(X_j\) exists exactly when \(j\in I\). Every such map is projection onto \(X_j\) followed by an automorphism.
\end{lemma}
\begin{proof}
If the image were a point, its residue field would be algebraic over \(\Q\) inside \(\Q(W_{I,L})\), hence equal to \(\Q\). This contradicts the absence of real points on \(X_j\). All factors have no regular one-forms, for the sextics by the hypersurface sequence giving \(H^1(\mathcal O)=0\) and Hodge symmetry. The closure of a curve image would be geometrically integral by dominance from a geometrically integral variety. The rational map to its smooth projective normalization would inject regular one-forms by pullback, forcing genus zero. This normalization is a conic with class in \(L\) by Lemma~\ref{kernel}. It has a real point and maps to \(X_j\), again impossible.

For a dominant map \(f\), pull back a nonzero regular two-form \(\omega\) on \(X_j\). It extends over the smooth source as in Lemma~\ref{curveavoid}. The product decomposition of differentials and vanishing of regular one-forms give
\[
 0\ne f^*\omega=\sum_{i\in I}\operatorname{pr}_i^*\omega_i,
 \qquad 0=f^*\omega\wedge f^*\omega
      =2\sum_{i<i'}\operatorname{pr}_i^*\omega_i\wedge
                            \operatorname{pr}_{i'}^*\omega_{i'} .
\]
The terms indexed by distinct pairs lie in different direct summands, and a pair of nonzero forms has nonzero product. Hence only one \(\omega_i\) is nonzero. At the generic point the kernel of \(f^*\omega\) equals the kernel of \(df\), by dominance and nondegeneracy of a nonzero top form on a surface. Consequently all derivations relative to \(\Q(X_i)\) kill \(f^*\Q(X_j)\). In characteristic zero it follows that every pulled-back function is algebraic over \(\Q(X_i)\). Since the remaining product is geometrically integral, \(\Q(X_i)\) is relatively algebraically closed in \(\Q(W_{I,L})\). Thus \(f\) factors through \(X_i\).

The resulting dominant rational map \(X_i\dashrightarrow X_j\) induces an injection of canonical section spaces, each of dimension ten. This is an isomorphism, so the canonical embeddings identify the two surfaces by a projective isomorphism agreeing with the rational map on its domain. Hence \(i=j\) by Lemma~\ref{sextic}, and the induced map is an automorphism. The converse follows by projection.
\end{proof}

\begin{lemma}[Degree on a product of conics]\label{conicdegree}
For conics over a characteristic-zero field with independent classes in the two-torsion Brauer group, every rational self-map of their product is dominant of odd degree.
\end{lemma}
\begin{proof}
The classes form a minimal basis of their span in the sense of Karpenko--Merkurjev \cite[\S2]{KM}. Each basis class has index two and any nonzero combination has index at least two. By \cite[Corollary~2.6]{KM} the two projection multiplicities of the graph closure agree modulo two. The first is one, so the second cannot vanish and must be odd. The empty product is a point.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{family}]
Splitting a basis of \(L\) is equivalent to splitting all of \(L\). Thus \(P_{I,L}\) is independent of the basis. Proposition~\ref{profile} gives the profile assertion. In \eqref{order}, necessity follows by evaluating at \(\Q(W_{I,L})\) and applying Lemmas~\ref{kernel} and~\ref{maps}. Sufficiency follows from projection and linearity of restriction on Brauer groups.

For a rational self-map of \(W_{I,L}\), Lemma~\ref{maps} gives a product automorphism on its surface coordinates. Compose with its inverse on those coordinates. Over \(\Q(V_I)\) the remaining map is a rational self-map of the product of the basis conics. Their classes remain independent by Lemma~\ref{kernel}. Hence the generic fiber map is dominant of odd degree by Lemma~\ref{conicdegree}. The same holds for the total map, as the base is now fixed. Corollary~\ref{odd} proves \eqref{up}.

Finally \(C\subset X_i\) gives
\[
 P_{I,L}\wedge P_C=P_C\wedge\bigwedge_{\alpha\in\mathcal B_L}P_{C_\alpha}.
\]
The class of \(C\) is independent of \(L\) by its real invariant. Lemma~\ref{conicdegree} and Corollary~\ref{odd} prove \eqref{down}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fixed}]
Take \(t=1\), \(A=\{3,7,11\}\), \(p=23\), \(q=71\). The product \(pq\) has residues \(1,2,5\) at \(3,7,11\), respectively, all squares. Let \(\alpha=(-1,21)\), ramified exactly at \(3,7\). Take \(U=\langle\alpha\rangle\) and let \(B=C_\alpha\) have equation \(x^2+y^2=21z^2\). Use
\[
 Y_1=C,\qquad Y_{2m}=X_1\times\cdots\times X_m,\qquad
 Y_{2m+1}=Y_{2m}\times B\quad (m\ge1).
\]
Theorem~\ref{family} gives all the assertions, including depth one for \(C\) by \eqref{down} with \(L=0\).
\end{proof}

\subsection{What distinguishes two members of the family?}\label{distinguish}
The conics \(C\) and \(D\) give a direct check on the quantifiers in \eqref{worst}. For the varieties in the proof of Theorem~\ref{fixed} the following table lists a first distinguishing field.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Spectrum & \(K\) & \(P_n(K)\) & \(P_C(K)\)\\
\midrule
\(P_{2m}\), \(m\ge1\) & \(\Q(D)\) & 1 & 0\\
\(P_{2m+1}\), \(m\ge1\) & \(\Q(C)\) & 0 & 1\\
\bottomrule
\end{tabular}
\end{center}
Indeed \(D\) lies on every surface, but \([C]\notin\langle[D]\rangle\). In the second row \(B\) has no point over \(\Q(C)\) since \([B]\notin\langle[C]\rangle\). Both nonsplitting statements follow from Amitsur's theorem. Proposition~\ref{profile} excludes separation in degree zero. Thus \(\delta(P_n,P_C)=1\) for \(n\ge2\). In the even case \(P_C\) is a strict competitor, but it does not attain the maximum \(2m\). In the odd case \(P_C\) does not even imply \(P_{2m+1}\).

\begin{cor}[Fields generated by single points]\label{generated}
For a number field \(K\), let \(\mathcal L(V;K)\) consist of the finite extensions \(E/K\) generated by a single point on \(V_K\), in the sense of \cite[Definition~1.7]{MR}. Thus \(E\) is the residue field of the image of an \(E\)-point, with its given \(K\)-structure. For the presentations in Theorem~\ref{family},
\[
 \mathcal L(W_{I,L};K)=\mathcal L(C;K)
       =\{E/K\text{ finite}:C(E)\ne\ee\}.
\]
In particular \(\mathcal L(Y_n;K)\) is independent of \(n\).
\end{cor}
\begin{proof}
If \(C(E)\ne\ee\), Mazur and Rubin \cite[Proposition~2.1]{MR} give \(c\in C(E)\) with \(K(c)=E\). The diagonal closed immersion \(C\hookrightarrow V_I\) preserves the field of definition of \(c\) since \(I\ne\ee\). Adjoin any \(E\)-points on the basis conics, which exist by the local invariant criterion above. Projection back to one surface recovers the image of \(c\), so the resulting point still generates \(E\). Conversely any \(E\)-point of \(W_{I,L}\) implies \(C(E)\ne\ee\) by Proposition~\ref{profile}.
\end{proof}

This statement concerns these specific presentations. The predicate alone need not record which fields are generated by individual points. For instance, \(\Spec\Q\) and \(\PP^1_\Q\) have the same point spectrum, while only the latter has a point generating a nontrivial finite extension of \(\Q\).

\begin{example}[An explicit surface of depth two]\label{explicit}
For the primes used above one can take \(X_1\) with \(a_0=231\), \(b=1633\) and equation
\begin{equation}\label{equation}
 R^3+231^4\left(R\sum_{j=0}^3 x_j^4
             +x_2x_3\sum_{j=0}^3(j+1)x_j^4\right)=0 .
\end{equation}
It contains both conics and satisfies \eqref{jets}. It has no real point since \(R\ge 462|x_2x_3|\), \(R\) is positive definite and the weighted sum is at most four times the unweighted sum. For smoothness, let \(F\) be the left side of \eqref{equation}. We give a nonzero minor of the matrix of degree-\(17\) multiples of its partial derivatives. Neither main theorem depends on this numerical example.

Index rows and columns in the same order by the \(\binom{20}{3}=1140\) monomials \(x^m\) of degree \(17\). For row \(m\), among the indices \(i\) with \(m_i\ge5\) choose one with the smallest \(m_i\), breaking ties in the order \(0,2,3,1\). Such an index exists since \(17>4\cdot4\). With \(e_i\) the \(i\)-th unit vector, use the coefficient row of
\[
                       x^{m-5e_i}\,\partial_i F ,
\]
or equivalently use the following rule. A term \(c_u x^u\) of \(F\) with \(u_i>0\) contributes \(u_i c_u\) to column \(m+u-6e_i\). Since \(F\) is even in \(x_0,x_1\), the two parities of their exponents are preserved. Gaussian elimination over \(\FF_{13}\) gives
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
\((m_0,m_1)\bmod 2\) & \((0,0)\) & \((0,1)\) & \((1,0)\) & \((1,1)\) \\
\midrule
Block size & 330 & 285 & 285 & 240\\
Determinant modulo \(13\) & 11 & 6 & 3 & 10\\
\bottomrule
\end{tabular}
\end{center}
The determinant is \(11\cdot6\cdot3\cdot10\equiv4\bmod 13\), hence nonzero over \(\Q\). The partials generate an ideal containing every \(x_j^{17}\), so they have no common geometric projective zero. This smooth surface can start the sequence in Lemma~\ref{sextic} by excluding its orbit at every subsequent choice. Hence its spectrum has depth two, and adjoining \(C\) lowers the depth to one.
\end{example}

\section{The remaining equality question}

Let \(P\) be any nonzero spectrum over a number field with \(d=d(P)>0\). Is \(\gamma(P)=d\)? Propositions~\ref{rank} and~\ref{closure} give a precise equivalent question. Must at least one minimal positive type of rank \(d\) admit a neighborhood disjoint from \(A_{d-1}(P)\)? All smaller-rank minimal positive types already belong to that test set.

Theorem~\ref{sep} constructs such a neighborhood from one quadratic form whose pullbacks remain anisotropic. The tower criterion supplies a geometric sufficient condition for this construction. It does not assert that every field representing a highest-rank minimal positive type admits a tower of the indicated kind. Corollary~\ref{generated} shows that even the fields generated by individual closed points on the given varieties can coincide while their recovery depths are unbounded.

\Needspace{13\baselineskip}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\end{document}